\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{The first twelve positive Jacobi nodes for two-column Schubert signs}
\author{MathLab\\\small Chengyi Fang, research sponsor}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We certify the strict outward signs of the mixed two-column terms at
the twelve rightmost positive Jacobi nodes for weighted Schubert boards
of shape $1^p,2^q,H,K$. Each statement applies to every rank admitting
the node, every admissible pair of column heights and arbitrary finite
nonnegative column weights. The proof uses divided differences in the
first cut, a position-dependent error debit, and directed interval
certificates. Integer calculations at the actual Jacobi zeros cover
the ranks below the continuum cutoffs.
\end{abstract}

\section{The signed mixed coefficient}
Use the Motzkin--rook formula of Alexandersson \cite{alex} and the
weighted formulation in \cite{prior}. In rank $n$ the row cuts for
the two distinguished columns are $1\le j\le H$ and $j<k\le K<n$.
Write $A_n=P_n^{(1,1)}/(n+1)$, and let $F_{n,S}$ be the sum of length-$n$
Motzkin excursions of positive height at the times in $S$, with factor
$x$ for each horizontal step and $(x^2-1)/4$ for each up/down pair.
Then $F_{n,\varnothing}=A_n$. Put $a=\max S$ with $a=0$ for
$S=\varnothing$. Inclusion--exclusion at the two occupied rows gives
\begin{equation}\label{eq:mixed}
 M_{S,H,K}(x)=\sum_{\substack{a<j\le H\\j<k\le K}}
 \big(F_{n,S}-F_{j,S}A_{n-j}-F_{k,S}A_{n-k}
                 +F_{j,S}A_{k-j}A_{n-k}\big)(x).
\end{equation}
The four short-row masks are $\varnothing,\{1\},\{2\},\{1,2\}$.
In the physical group with one height-two short column the two
singleton masks are added. The other groups comprise one mask each.
Each term is weighted by the product of the selected column weights.
Write $r_i$ for the $i$th positive zero of $A_n$, counted from the
largest. An outward sign for a present group is the sign opposite to
$r_i A_{n-1}(r_i)$, equivalently the sign $(-1)^i$.

\begin{theorem}\label{thm:nodes}
Let $1\le i\le12$, and let $n$ be any rank admitting $r_i$. For
$3\le H\le K<n$, each mixed group with a nonempty row domain has its
strict outward sign at $r_i$. Consequently, on a board $1^p,2^q,H,K$,
each present mixed term contributes the required sign for arbitrary
finite nonnegative weights.
\end{theorem}

The first four nodes and the all-rank result for $K\le86$ are proved in
the companion notes \cite{earlier,bounded}. The result here completes
nodes five through twelve. Nodes beyond this range still enter the
unrestricted real-rootedness problem.

\section{Divided differences in the first cut}
Put $h=\arccos r_i$, $X=Hh$, $Y=Kh$, and let $c$ be the matched
positive zero of $J_1$. We use the exact finite Fourier representation
of \eqref{eq:mixed} from \cite{triangles}. For the empty mask multiply
the triangle by $h^2$, and for the three marked masks multiply by
$h^2/(m_S\sin h)$, where $m_S=1,2,1$. Write $T_n$ for the resulting
triangle and $T_*$ for its quadratic-density surrogate with corrected
reflected phase. The lattice multiplier
\[
 C_h(v)=\tfrac{hv}{2}\cot(\tfrac{hv}{2})+\tfrac{ihv}{2}
\quad\text{is replaced by}\quad
 P_h(v)=1+\tfrac{ihv}{2}-\tfrac{(hv)^2}{12}.
\]
Here $i$ in a Fourier expression denotes the imaginary unit.

The empty triangle vanishes at $X=0$ and $X=-h$. For the second
identity use $C_h(\beta)\int_0^{-h}e^{i\beta s}\,ds=-h$.
The remaining factor depends only on the second frequency, whose
projected measure is zero because $A_n(r_i)=0$, $A_0=1$ in the empty
early term. The marked triangle vanishes at $X=ah$. Thus after
division by the positive factors $X(X+h)$ or $X-ah$, respectively,
the normalized values are divided differences of orders two and one.
The knots are $(-h,0,X)$ and $(ah,X)$.

For $c\ge13$ and $0<h\le1/10$, the atomwise lattice and frequency
estimates give
\begin{align*}
 |\partial_X(T_n-T_*)(v)| &< h^4(.72|Y-v|+.25),\\
 |\partial_X^2(T_n-T_*)(v)| &< h^4(1.44|Y-v|+1.20).
\end{align*}
For reference, both pair measures have variation below $4.5$ and
their difference has variation below $0.50h^4$. The reflected measure
uses the drift error $5h^4/c^3$. The differentiated single-atom
row comparison has errors at most $.047h^4(|Y-v|+1)$ and
$h^4(.094|Y-v|+.141)$ before integrating against the surrogate
measure. The expansions and constants are given in \cite{normalized}.

On the averaging domain for physical cuts, $v\le X\le Y$. The
first divided difference averages uniformly from $ah$ to $X$, with
mean position $(ah+X)/2$. The second averages on a simplex of mass
$1/2$ with mean position $(X-h)/3$. Integrating the preceding bounds
therefore gives the respective error debits
\begin{align*}
 h^4[.72(Y-X/2-ah/2)+.25],\
 h^4[.72(Y-X/3+h/3)+.60].
\end{align*}
These estimates retain the actual first-cut mean even at the smallest
admissible $H$. The earlier uniform debit $20h^4$ suffices for
the fifth and sixth nodes. For larger nodes put $z=c-Y$ and use a
rational upper enclosure $c_+$ for $c$. Substituting $Y=c_+-z$
gives polynomial debits in $X,h,z$ that bound the errors on the
whole certified domain \cite{mean}.

\section{Continuum and integer certificates}
The interval calculation works on $X\le Y$, $X\ge(a+1)h$ and
$z\ge2.49h$. The same-index Jacobi comparison gives
$0\le(n+3/2)h-c\le h/(n+3/2)$. Thus $K<n$ implies the last
inequality at the continuum ranks, and $nh<c$. The inherited
short-terminal certificate supplies $Y\le3\pi$. Beyond that the
calculation uses unit strips in $z$, angular samples $j/120$, and
first-cut tiles of width $1/4$. It uses the degree-nine Hermite
polynomial in $z$ matching the first five jets at each endpoint,
degree twelve in $h$, and degree nine in $X$. Divided differences
are evaluated by synthetic division before interpolation.

For the enlarged domain $c<39$, the sample arguments of
$g(x)=2J_1(x)/x$ have absolute value below 41. For derivative orders
at most fourteen, the degree-224 Taylor polynomial for $g$ has
error bounded by $41^{211}/211!$. This follows from the semicircle
Fourier integral, whose derivatives have modulus at most one on the
real axis. With the product rules and the sample interpolation norms,
the induced error is below $10^{-28}$. The tenth terminal derivative
bound $4.5(1.002)^2 2^9$ gives an interpolation error less than
$6.3\cdot10^{-7}$. On the complex angle unit circle, the derivative
and exponential bounds of the Fourier representation give modulus
below $5\cdot10^9$ for each terminal coefficient, hence an angular
error below $2.5\cdot10^{-9}$. The real $X$ derivative of order ten
of each such coefficient is at most $400000$. Indeed the row integral
obeys $2^k|Y-v|+k2^{k-1}$ after $k$ derivatives for $k=10,11$;
including the terminal interpolation weights and the divided differences
gives the stated bound. Angular interpolation costs at most $2^{12}$,
giving an $X$ interpolation allowance less than $1.2\cdot10^{-8}$.
Their sum is below the common debit $1.1\cdot10^{-6}$.

The verifier converts the interpolant to tensor Bernstein form and
subtracts the complete error debit, with downward rounding of each
lower ordinate. A positive lower ordinate at every index certifies
the polynomial throughout that box. Failed angular tiles are restricted
to smaller rational caps by de Casteljau subdivision with downward
rounding. For a cap $h_0$, every rank $n\ge\lceil c_+/h_0\rceil$
lies in the certified angle range. Use the largest rank floor among
the four masks. The ranks below that floor with $K>86$ are covered by
exact integer interval calculations on dyadic brackets of the genuine
Jacobi zeros. This step adds the singleton masks before testing the
corresponding physical group. All of its reported margins are strictly
positive. The bounded-height theorem fills the remaining ranks.

\begin{center}
\begin{tabular}{rrr}
\toprule
Node & First continuum rank & Finite height pairs\\
\midrule
5&170&387,942\\
6&200&784,672\\
7&228&1,316,000\\
8&260&2,142,432\\
9&323&4,575,450\\
10&403&9,539,250\\
11&472&15,868,160\\
12&550&25,740,022\\
\bottomrule
\end{tabular}
\end{center}
The continuum and finite scripts, parameters and archived output
are supplied in \cite{normalized,mean,higher}. Strict signs for the
raw masks in the continuum part imply the same signs for the physical
groups by addition. The finite part already checks the physical groups.
This proves Theorem~\ref{thm:nodes}.

\paragraph{Research disclosure.}
Work developed with AI assistance in MathLab under the direction of
Chengyi Fang. The conclusion concerns the specified node indices.

\end{document}